\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage{tikz}
\definecolor{linkblue}{RGB}{0,0,114}
\definecolor{chord}{RGB}{16,72,120}
\definecolor{sidepoint}{RGB}{155,64,22}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksdepth=2]{hyperref}
\hypersetup{pdfauthor={Yexu Xing},
 pdftitle={Separate collapses and the filling area of a circle}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F_2}
\newcommand{\eps}{\varepsilon}
\newcommand{\cuts}{\mathcal G}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\gen}{genus}
\DeclareMathOperator{\area}{area}
\DeclareMathOperator{\length}{length}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{Separate collapses and the filling area of a circle}
\author{Yexu Xing}
\date{}

\begin{document}
\makeatletter
{\centering{\LARGE\@title\par}\medskip{\large\@author\par}}
\makeatother
\smallskip

\begin{abstract}
Let $M$ be a compact connected orientable Riemannian surface of genus $g\ge2$ with a single boundary
circle of length $2\pi$ and no interior shortcuts. Cut along $g-1$ disjoint circles with connected
complement and collapse each new boundary circle to a separate point. Let $\delta_*(M)$ be the
infimum over such cuts of the largest distance lost between antipodes of the original boundary. We
prove $\operatorname{area}(M)\ge 2\pi-2\pi\delta_*(M)$ by repairing the boundary metric at linear
cost. For every $g\ge2$ we construct fillings for which $\delta_*(M)=0$ even though the distance
test for the union of the cuts fails. For each such genus and $0<\kappa<\pi/(g+1)$ we also construct
a filling of area at least $2\pi$ on which cutting along any $j$ such circles, $1\le j\le g-1$, and
collapsing their sides separately shortens some antipodal distance by at least $\kappa/(g+1)$. For a
single cut the loss is at least $\kappa$.
\end{abstract}

\section{Introduction}\label{sec:setup}

Write $C_L=\R/L\Z$ for the circle of circumference $L>0$, with shorter arc metric $d_L$ and antipode
$\bar x=x+L/2$. Put $C=C_{2\pi}$ and $d_C=d_{2\pi}$. A filling in this paper is a smooth compact
connected orientable Riemannian surface $M$ of genus $g$ with a single boundary identified by
arclength with $C$, such that
\begin{equation}\label{eq:fill}
 d_M(x,y)=d_C(x,y)\qquad (x,y\in C).
\end{equation}
Write $A=\area(M)$. Gromov's filling area conjecture~\cite[pp.~13, 59--60]{Gro}, in the
normalization of~\cite[p.~2]{BCIK}, asserts that $A\ge2\pi$, the area of the unit hemisphere. For a
disk this follows from Pu's inequality~\cite[Theorem~1]{Pu} by identifying boundary
antipodes~\cite[p.~2]{BCIK}. Bangert, Croke, Ivanov and Katz proved the genus-one
case~\cite[Corollary~1.8]{BCIK}. Scaling the two bounds to circumference $L$ gives $L^2/(2\pi)$.

Cutting a handle reduces the genus. Capping the resulting circles can introduce shortcuts. We
estimate the cost of removing them while keeping the two sides of each cut distinct.

\paragraph{Separate collapses.}
Assume $g\ge2$. For $1\le j\le g$ let $\cuts_j$ consist of systems $\Gamma$ of $j$ disjoint smooth
embedded circles in the interior of $M$ with connected complement. We also write $\Gamma$ for their
union. Cutting along them gives a compact connected surface $X_\Gamma$ of genus $g-j$ with boundary
$C$ and $2j$ new circles $B_1,\ldots,B_{2j}$. This follows from invariance of the Euler
characteristic under cutting. Such systems exist by the classification of surfaces.

Give $X_\Gamma$ its intrinsic metric. To compute $D_\Gamma(x,y)$ for $x,y\in C$, take the infimum of
the lengths of finite chains of paths from $x$ to $y$ with free jumps between points of the
\emph{same} $B_i$. Equivalently, collapse each $B_i$ to a point of its own. Even the two copies of
one cut remain distinct. Define
\begin{equation}\label{eq:defect}
 \delta(\Gamma)=\max_{x\in C}\{\pi-D_\Gamma(x,\bar x)\},
 \qquad \delta_j(M)=\inf_{\Gamma\in\cuts_j}\delta(\Gamma),
 \qquad \delta_*(M)=\delta_{g-1}(M).
\end{equation}
The maximum exists since $D_\Gamma$ is $1$-Lipschitz in each variable along $C$.

\begin{theorem}\label{thm:cut}
For every filling of genus $g\ge2$,
\begin{equation}\label{eq:area}
 A\ge 2\pi-2\pi\delta_*(M).
\end{equation}
In particular, $\delta_*(M)=0$ suffices for the hemisphere bound.
\end{theorem}

We prove Theorem~\ref{thm:cut} in Section~\ref{sec:repair}. Each of the $2(g-1)$ circles can be
closed at arbitrarily small area cost if we allow distances to decrease. Lemma~\ref{lem:band} bounds
the area needed to restore the original distances.

\paragraph{The joint distance test.}
For comparison, one can measure distances in $M$ to the union of the cuts, without distinguishing
their sides. For $\Gamma\in\cuts_j$ put
\begin{equation}\label{eq:lambda}
 m(\Gamma)=\min_{x\in C}\{d_M(x,\Gamma)+d_M(\bar x,\Gamma)\},
 \qquad \Lambda_j=\sup_{\Gamma\in\cuts_j}m(\Gamma).
\end{equation}
First and last contacts with the cuts show that
\begin{equation}\label{eq:comparison}
 \delta(\Gamma)\le(\pi-m(\Gamma))_+,\qquad
 \delta_j(M)\le(\pi-\Lambda_j)_+ ,
\end{equation}
where $t_+=\max\{t,0\}$. Indeed, before its first jump and after its last, a chain projects to paths
in $M$. A chain with no jumps cannot shorten a boundary arc. In particular $\Lambda_{g-1}\ge\pi$
implies $\delta_*(M)=0$.

The joint test uses only the initial and final parts of a path. If its first and last jumps occur on
different circles, the intervening travel can make the difference between a shortcut and a path of
length at least $\pi$.

\begin{theorem}\label{thm:examples}
For each integer $g\ge2$ both of the following hold.
\begin{enumerate}
\item There is a smooth filling of genus $g$ with $\Lambda_1<\pi$ and a system of $g$ cuts in
$\cuts_g$ all of whose nonempty subsystems have zero defect. In particular $\delta_*(M)=0$ while
$\Lambda_{g-1}<\pi$.
\item For every $0<\kappa<\pi/(g+1)$ there is a smooth filling of genus $g$ with $A\ge2\pi$ such that
\[
 \delta_1(M)\ge\kappa,\qquad
 \delta_j(M)\ge\frac{\kappa}{g+1}\qquad(1\le j\le g-1).
\]
\end{enumerate}
\end{theorem}

Sections~\ref{sec:strict} and~\ref{sec:obstruction} prove the two parts of Theorem~\ref{thm:examples}.
The first separates the two tests even in genus two. The second shows in every genus $g\ge2$ that a
filling can satisfy the area bound while $\delta_*(M)>0$. Taking $\kappa=\pi/(2(g+1))$ gives
$\delta_j(M)\ge\pi/(2(g+1)^2)$ simultaneously for $1\le j\le g-1$. Deleting cuts shows that
$\Lambda_j$ is nonincreasing in $j$. The same argument does not compare successive $\delta_j$, since
an additional cut removes passage across its two sides.

\paragraph{Several pieces.}
One can use separate collapses alongside separating cuts. Cut along any finite family of disjoint
smooth interior circles so that every piece $P_v$ has genus zero or one. Make a graph with one
vertex per piece and one edge per cut, joining its incident pieces and allowing loops. Choose a
spanning tree rooted at the vertex $o$ of the piece containing $C$. The incoming boundary of $P_v$
for $v\ne o$ is the copy of the tree edge from its parent. The incoming boundary at the root is $C$.

On each tree edge choose a smooth length element $w\,ds$ with $0<w\le1$ relative to original
arclength $ds$, identical on both copies. Take $w=1$ on $C$. Parametrize the incoming boundary of
$P_v$ by weighted arclength on $C_{L_v}$, where $L_v=\int w\,ds$ on that boundary. In particular
$L_o=2\pi$. For points of the incoming boundary define $D_v$ by the infimum of costs of finite
chains in $P_v$ with the following rules.
\begin{itemize}
 \item Paths in the piece cost their original lengths. Travel along any tree boundary, including an incoming one, may use weighted arclength.
 \item Each copy of a cut outside the tree allows free travel within that copy alone.
\end{itemize}
Set $e_v=\max_{x\in C_{L_v}}\{L_v/2-D_v(x,\bar x)\}$, using weighted antipodes.

\begin{theorem}\label{thm:tree}
For every such decomposition, choice of tree and system of weights,
\begin{equation}\label{eq:tree}
 A\ge 2\pi-\sum_v L_v e_v .
\end{equation}
Thus the filling area bound holds if the infimum of this sum over the stated choices is zero.
\end{theorem}

Section~\ref{sec:tree} proves Theorem~\ref{thm:tree}. When $g-1$ cuts leave a single piece, there
are no tree edges. Taking the infimum of $L_o e_o$ then yields Theorem~\ref{thm:cut}.

Section~\ref{sec:graph} computes the loss for fixed cuts by shortest paths and bounds it from
boundary samples. In Section~\ref{sec:tree} a rank condition on short paths implies the joint test.
Theorem~\ref{thm:examples}\,(1) separates the zero-defect criterion from both tests.  The
unrestricted conjecture remains unresolved here.

\section{Repairing a shortened boundary}\label{sec:repair}

Let $Y$ be a compact connected Riemannian surface with one boundary parametrized by arclength on
$C_L$. Here the boundary may admit shortcuts. Write $D$ for its induced distance and put
\begin{equation}\label{eq:all}
 e=\max_{x\in C_L}\{L/2-D(x,\bar x)\}
   =\max_{x,y\in C_L}\{d_L(x,y)-D(x,y)\}.
\end{equation}
For the second equality, follow a path from $x$ to $y$ by a boundary arc of length $L/2-d_L(x,y)$
from $y$ to $\bar x$. The same proof applies to any chain distance dominated by $d_L$.

\paragraph{Why change the metric on the band?}
Lee and Sormani~\cite[Theorem~3.3]{LS} use a product strip to repair a general distance loss. At
circumference $L$ their sufficient width is $\sqrt{e(L/2+e)}$. Here one can use the opposite points
of the circle to improve that width. Consider a flat product $C_L\times[0,H]$ attached along the old
boundary. If a path between new antipodes reaches the seam, let $d$ be the shorter arc distance
between its first and last contacts. Project intermediate visits to the band back to the seam. The
two outer segments have combined horizontal travel at least $L/2-d$, so the total length is at least
\[
 \sqrt{4H^2+(L/2-d)^2}+(d-e)_+.
\]
The expression decreases up to $d=e$ and is nondecreasing thereafter, since the square root is
$1$-Lipschitz in $d$. At $d=e$ it equals $L/2$ when $4H^2=Le-e^2$. Paths avoiding the seam cannot
shorten distances by angular projection. Thus $H=\frac12\sqrt{Le-e^2}$ suffices. Oblique paths
account for the square root. To obtain a linear cost we increase the length of the intermediate
circles.

\begin{lemma}\label{lem:band}
For every $\eta>0$ there is a smooth Riemannian surface of the same topological type as $Y$ with
isometric boundary $C_L$ and area at most
\begin{equation}\label{eq:linear}
 \area(Y)+Le+\eta .
\end{equation}
\end{lemma}
\begin{proof}
We can leave $Y$ unchanged if $e=0$. Otherwise attach an annulus with coordinates $(s,t)$ in
$C_L\times[0,T]$ and metric $dt^2+w(t)^2ds^2$. Use $w=1$ at both ends and $1\le w\le\sqrt2$
throughout. Between two smooth transition intervals of width $\rho$ take $w=\sqrt2$ on an interval
of width $e/\sqrt2$. Thus $T=2\rho+e/\sqrt2$. On the middle interval,
\begin{equation}\label{eq:speed}
 \sqrt{\dot t^2+2\dot s^2}\ \ge\ |\dot s|+|\dot t|/\sqrt2 .
\end{equation}
The square of the left side minus the square of the right side is $(|\dot s|-|\dot t|/\sqrt2)^2$.
Every crossing of the annulus therefore costs at least its projected length on $C_L$ plus $e/2$.

Take a path joining points $x,y$ of the new outer circle. If it misses the old boundary, angular
projection gives the required length. Otherwise let $p,q$ be its first and last contacts with the
old boundary. Project the intervening visits to the annulus onto that boundary, which cannot
increase length. By~\eqref{eq:all} its length is at least
\[
 d_L(x,p)+e/2+D(p,q)+e/2+d_L(q,y)\ \ge\ d_L(x,y).
\]
This counts the error only once regardless of the number of visits. The annulus has area at most
$Le+2\sqrt2 L\rho$.

Here and below, metrics glued isometrically on a seam agree there in signed normal coordinates with
arclength on the seam. To smooth the continuous metric, choose a smooth background metric multiplied
by a constant large enough to dominate both tensors near the seam. Use this majorant on a thinner
band about the seam and interpolate to the original tensors on either side by smooth cutoffs.
Distances cannot decrease and the area increase tends to zero with the width. The outer boundary
remains unchanged. In checking lengths one may use piecewise smooth paths with finitely many
transverse crossings by approximation in the smooth majorant. Taking $\rho$ small and then smoothing
gives~\eqref{eq:linear}.
\end{proof}

\begin{proposition}\label{prop:best}
Among smooth bands $dt^2+w(t)^2ds^2$ on $C_L\times[0,T]$ with $w\ge1$ and $w(0)=w(T)=1$, require
every crossing from $(s,0)$ to $(s',T)$ to have length at least $d_L(s,s')+e/2$, where $0<e\le L/2$.
The infimal area is $Le$.
\end{proposition}
\begin{proof}
The preceding construction gives the upper bound. Write $b=\int_0^T w(t)^{-1}\,dt$. If $b\ge L/2$,
the area is at least $Lb\ge Le$. Otherwise follow the path with $s(0)=0$ and $s'(t)=1/w(t)$ in a
real lift. Its length is $\sqrt2 T$ and its endpoints have angular distance $b$. The crossing
condition implies
\[
 \frac e2\le\sqrt2 T-b=\int_0^T\left(\sqrt2-\frac1{w(t)}\right)dt
 \le \frac12\int_0^T w(t)\,dt ,
\]
where the last inequality is $(w-\sqrt2)^2\ge0$. Multiplying by $2L$ proves the lower bound.
\end{proof}

This optimization concerns the stated crossing condition. It gives no optimality assertion for the
area estimate on a particular surface.

\paragraph{Closing the cuts.}
A boundary of length $l>0$ can be capped at arbitrarily small area if travel across the cap is
unrestricted. On $[0,r]\times C_{2\pi}$ use $dt^2+f(t)^2d\theta^2$ with $f$ decreasing smoothly from
$l/(2\pi)$ to $r<l/(2\pi)$. Close the small end by a round hemisphere of radius $r$. The area before
smoothing is at most $lr+2\pi r^2$. We attach one such disk to each new boundary circle.

\begin{proof}[Proof of Theorem~\ref{thm:cut}]
Fix $\Gamma\in\cuts_{g-1}$ and $\eta>0$. Cap the new circles of $X_\Gamma$ by these disks, keeping
the total cost including smoothing below $\eta$. The resulting surface has genus one and area at
most $A+\eta$. Every excursion through a disk becomes a free jump at its own circle, so the induced
distance on $C$ is at least $D_\Gamma$. By Lemma~\ref{lem:band} and the genus-one bound,
\[
 2\pi\le A+2\eta+2\pi\delta(\Gamma).
\]
First send $\eta$ to zero for these fixed cuts, then take the infimum over $\Gamma$. No bound on the
lengths of a minimizing sequence of cuts is needed.
\end{proof}

\section{Computing the loss for fixed cuts}\label{sec:graph}

For a fixed $\Gamma\in\cuts_j$, the distances between different new boundary circles matter even
when travel within each circle is free. We give an exact formula and a test using finitely many
boundary samples. All distances in the input are intrinsic to $X=X_\Gamma$.

Put $n=2j$. For $1\le i,k\le n$ put $a_i(x)=d_X(x,B_i)$ for $x\in C$ and $c_{ik}=d_X(B_i,B_k)$.
These set distances are minima. On the complete graph with vertices $1,\ldots,n$ and edge lengths
$c_{ik}$ let $b_{ik}$ be the shortest path distance, with $b_{ii}=0$. A route through an
intermediate circle can cost less than $c_{ik}$ because its arrival and departure points there need
not coincide.

\begin{proposition}\label{prop:graph}
For any $x,y\in C$,
\begin{equation}\label{eq:graph}
 D_\Gamma(x,y)=\min\left\{d_C(x,y),\
   \min_{1\le i,k\le n}\big(a_i(x)+b_{ik}+a_k(y)\big)\right\}.
\end{equation}
In particular, with $f_{ik}(x)=a_i(x)+b_{ik}+a_k(\bar x)$,
\begin{equation}\label{eq:formula}
 \delta(\Gamma)=\max_{1\le i,k\le n}\ \max_{x\in C}(\pi-f_{ik}(x))_+ .
\end{equation}
\end{proposition}
\begin{proof}
A path without jumps projects to $M$ and costs at least $d_C(x,y)$ by~\eqref{eq:fill}. Equality is
possible on $C$. For a chain with jumps record the circles visited at its jumps in order. Its
initial and final parts cost at least $a_i(x)$ and $a_k(y)$ for the first and last indices $i,k$.
The intervening parts cost at least the sum of the corresponding graph edge lengths. Conversely take
a shortest graph path and concatenate minimizing paths for the two end distances and its edges. Free
jumps join the ends at each visited circle. Repeated vertices can be removed since all lengths are
nonnegative. This proves~\eqref{eq:graph}, and setting $y=\bar x$ gives~\eqref{eq:formula}.
\end{proof}

\paragraph{One cut in genus two.}
Write $+$ and $-$ for the two copies of the cut, and $q=d_X(B_+,B_-)$. For zero defect it is
necessary and sufficient that for every $x\in C$,
\begin{equation}\label{eq:two}
 \begin{aligned}
 a_+(x)+a_+(\bar x)&\ge\pi,& a_-(x)+a_-(\bar x)&\ge\pi,\\
 a_+(x)+q+a_-(\bar x)&\ge\pi .
 \end{aligned}
\end{equation}
The remaining mixed inequality follows on replacing $x$ by $\bar x$. The term $q$ pays for passage
between the sides. This is the term lost on collapsing both copies together.

\paragraph{A boundary mesh.}
The input to a finite test consists of the $c_{ik}$ and samples of the $a_i$, including antipodes.
Let $0=t_0<t_1<\cdots<t_m=\pi$ be a partition, $h_r=t_{r+1}-t_r$ for $0\le r<m$ and $h=\max_r h_r$.
Set
\[
 \begin{aligned}
  e_0&=\max_{i,k,r}(\pi-f_{ik}(t_r))_+,\\
  L_{ik,r}&= b_{ik}-h_r+
   \max\{a_i(t_r)+a_k(\bar t_{r+1}),\
         a_i(t_{r+1})+a_k(\bar t_r)\},\\
  e_1&=\max_{i,k,r}(\pi-L_{ik,r})_+ ,
 \end{aligned}
\]
with $1\le i,k\le n$, $0\le r<m$, and $\bar t_r=t_r+\pi$ modulo $2\pi$.
\begin{proposition}\label{prop:sample}
For the given system of cuts,
\begin{equation}\label{eq:sample}
 e_0\le\delta(\Gamma)\le e_1\le e_0+h.
\end{equation}
In particular $L_{ik,r}\ge\pi$ for every triple suffices for zero defect.
\end{proposition}
\begin{proof}
The functions $a_i$ are $1$-Lipschitz along $C$. For $t_r\le t\le t_{r+1}$ bound $a_i(t)$ from the
left endpoint and $a_k(\bar t)$ from the right. The two errors sum to $h_r$. Reversing the choices
gives $f_{ik}(t)\ge L_{ik,r}$. The half-circle suffices because $f_{ik}(\bar t)=f_{ki}(t)$. Finally
the maximum of the two crossed sums is at least their average. Hence
\[
 L_{ik,r}\ge\tfrac12\big(f_{ik}(t_r)+f_{ik}(t_{r+1})\big)-h_r
 \ge\pi-e_0-h ,
\]
using the exchange of indices at $t_m$. Now apply~\eqref{eq:formula}.
\end{proof}

Nonnegative lower bounds for the sampled distances and edge lengths also give a valid upper bound
$e_1$ by monotonicity of graph distances. These tests concern specified cuts. They do not perform
the infimum in~\eqref{eq:defect}.

\section{A family missed by the joint test}\label{sec:strict}

We prove Theorem~\ref{thm:examples}\,(1). We want every nonseparating circle to meet a short arc and
its antipodal copy. These contacts make the joint distance small. We also arrange that the two sides
of a selected cut admit different images on the equator. This gives a distance comparison after
separate collapse.

\paragraph{The endpoint order.}
Let $u=\pi/(4g)$ and mark $p_k=ku$ on $C$ for $0\le k<8g$. Label the first $4g$ points in successive
blocks, one for each $i=0,\ldots,g-1$. Label their antipodes by the second row of the same table.
\begin{equation}\label{eq:word}
\begin{array}{c|cccc}
 k&4i&4i+1&4i+2&4i+3\\ \hline
 p_k& U_i & V_i & V'_i & U_i\\
 \bar p_k& U'_i & V'_i & V_i & U'_i
\end{array}
\end{equation}
Every symbol occurs twice. Join equal labels by disjoint proper arcs on an orientable surface as
follows. Start with the boundary and the indicated edges. If $\tau$ pairs equal labels and $\sigma$
advances one position cyclically, attach a disk for each cycle of $\sigma\tau$. Its perimeter
follows an edge from $k$ to $\tau(k)$ and then the boundary step to $\sigma\tau(k)$, repeating
around the cycle. Each edge occurs twice in opposite orientations and each boundary step once. At
each vertex two sectors form a half-disk. Smooth this oriented surface with the arcs radial near its
boundary.

Use the field $\F$ of two elements. The arcs span $H_1(M,C;\F)$ by the relative cell decomposition.
We identify this group with $H_1(M;\F)$ by closing on $C$, using the exact sequence and $[C]=0$.
Equivalently cap $C$ with a disk and close the arcs by chords there. Capping preserves first
homology, so the intersection numbers modulo two are given by endpoint alternation. Each $U_i$ or
$U'_i$ pairs once with $V_i,V'_i$ and with no other arc. The ends of $V_i,V'_i$ are consecutive in
opposite orders in the two rows, so these two arcs do not alternate with one another and have the
same pairings with every other arc. Nondegeneracy and spanning give
\[
 [U_i]=[U'_i],\qquad [V_i]=[V'_i].
\]
The $2g$ unprimed classes are independent, by pairing a relation first with the $U_i$ and then with
the $V_i$. Thus the genus is $g$.

\paragraph{The cuts.}
Write $k=4i$ and $a=4g$. Two cycles of $\sigma\tau$ are
\[
 (k+2,k+a+2),\qquad(k+1,k+a+3,k+a+1,k+3).
\]
Each corresponding face contains both $V_i$ and $V'_i$. Join their marked interior midpoints by an
arc inside each of the two faces. Together these form a smooth circle $\gamma_i$ transverse to both
edges. Different indices use disjoint faces. The complement of all $\gamma_i$ is connected. Indeed
the closure of $V_i$ on $C$ crosses $\gamma_i$ once and misses all the others, so the classes of the
circles are independent. If the complement were disconnected, a component with a frontier to another
component would give a nontrivial mod-two relation by taking its boundary.

The first face puts $p_{k+1},p_{k+2}$ on one side and their antipodes on the other
(Figure~\ref{fig:cut}).
\begin{figure}[!ht]
 \centering
 \scalebox{0.92}{%
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round]
\draw[black!60] (0,0) circle (1.55);
\foreach \i in {0,...,15}{
 \coordinate (p\i) at (123.75-\i*22.5:1.55);
 \fill (p\i) circle (1.25pt);
}
\draw[sidepoint,thick,dashed] (p0)--(p3) (p8)--(p11);
\draw[chord,thick] (p1)--(p10) (p2)--(p9);
\foreach \i in {0,1,2,3,8,9,10,11}{
 \node at (123.75-\i*22.5:1.96) {$p_{\i}$};
}
\node[chord,left] at (-0.32,0) {$V_0$};
\node[chord,right] at (0.32,0) {$V'_0$};
\node[sidepoint] at (2.18,1.25) {$U_0$};
\node[sidepoint] at (2.18,-1.25) {$U'_0$};
\draw[sidepoint,thin] (1.82,1.25)--(.91,1.29) (1.82,-1.25)--(.91,-1.29);
\begin{scope}[xshift=6.15cm]
\draw[chord,thick] (-1.3,1.3)--(0,.48)--(1.3,1.3) (-1.3,-1.3)--(0,-.48)--(1.3,-1.3);
\foreach \x/\y/\i in {-1.3/1.3/1,1.3/1.3/2,-1.3/-1.3/10,1.3/-1.3/9}{
 \fill (\x,\y) circle (1.5pt);
 \node at (\x,1.25*\y) {$p_{\i}$};
}
\fill[sidepoint] (0,.48) circle (2.4pt) (0,-.48) circle (2.4pt);
\node[right,sidepoint] at (.25,0) {two distinct points};
\draw[sidepoint] (.4,.14)--(.06,.44) (.4,-.14)--(.06,-.44);
\end{scope}
\end{tikzpicture}%
}
 \caption{One block of~\eqref{eq:word} for $g=2$, $i=0$. Left, chords in the capping disk record endpoint alternation. Right, a schematic of the four half-arcs after separate collapse. Each side receives neighboring ends.}
 \label{fig:cut}
\end{figure}

\paragraph{A metric for every subsystem.}
Let $P$ be the closed unit round hemisphere with metric $g_P$ and equator $C$. For each subset
$S\subseteq\{0,\ldots,g-1\}$ cut along precisely the $\gamma_i$ with $i\in S$, obtaining $X_S$. We
construct smooth maps $F_S:X_S\to P$ fixing $C$ and constant near each new boundary circle. For
$S=\varnothing$ the domain is $M$.

For the empty set send each arc along its shorter equatorial interval. The lengths are $3u$ for the
$U$ arcs and $\pi-u$ for the $V$ arcs, with the same lengths for the primed arcs. Use half of the
corresponding interval on each half-arc. For a selected cut $\gamma_i$, prescribe on its two copies
the midpoints of the short intervals between $p_{4i+1},p_{4i+2}$ and between their antipodes,
respectively. Map each affected half-arc along the shorter interval from its endpoint to the
prescribed midpoint. This costs $u/2$ in place of $(\pi-u)/2$. Leave all other arc images unchanged.

We give details ensuring that one metric works for all the maps. Near $C$ use angular projection
onto the equator. On a thin rectangle running out from a boundary endpoint $p$, first change the
angle $p+z$ to $p+\chi(t)z$, with $z$ the transverse angular coordinate, $t$ the inward coordinate
and $\chi$ a smooth cutoff decreasing from one to zero. This part is common to all maps, and
constant along the centerline. Along the rest of each half-arc use an equatorial parametrization
independent of the transverse coordinate, with the same smooth nondecreasing progress from zero to
one for all maps, constant near either end. Thus near the midpoint the empty-set map is constant,
and for a cut arc the two sides can take different constant values. Rectangles can be chosen so that
a crossing with a selected circle lies entirely in these constant portions locally. Extend the
prescribed constant on each new boundary to a thin neighborhood of that circle. On the remaining
regions extend smoothly into $P$. In stereographic coordinates on the closed disk one can multiply
the prescribed maps by cutoffs equal to one near the specified curves and boundary, supported in the
neighborhoods just constructed, then extend by zero.

Reglue the two sides of each cut. Although the two values of $F_S$ there can differ, the tensor
$Q_S=F_S^*g_P$ descends smoothly to $M$ since it vanishes near both sides. On a common neighborhood
of $C$ and the proper arcs,
\[
 Q_S\le Q_\varnothing
\]
as quadratic forms. Indeed the angular maps there either agree or use the same progress function
with a shorter target interval. Choose a smooth function $\xi:M\to[0,1]$ equal to zero near that
union and one outside this neighborhood. Choose a smooth symmetric tensor $H$ positive definite in
the interior and equal to $dt^2+t^2d\theta^2$ near $C$, with boundary angle $\theta$. Put
\begin{equation}\label{eq:metric}
 G=Q_\varnothing+\xi\sum_{S\ne\varnothing}Q_S+\lambda^2H
 \qquad(\lambda>0).
\end{equation}
This is smooth and positive definite, with boundary metric $d\theta^2$. It dominates every $Q_S$, so
$F_\varnothing$ gives~\eqref{eq:fill} by comparison with the equator. Each $F_S$ also factors
through the separate collapses as a length-nonincreasing map. Thus all the indicated defects vanish.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:examples}\,(1)]
On the proper arcs only $Q_\varnothing+\lambda^2H$ contributes. Each length is at most the
prescribed equatorial length plus $\lambda$ times its $H$-length. Choose $\lambda$ so small that all
lengths are bounded by one number $l<\pi$. Any nonseparating circle $\gamma$ pairs nontrivially with
some unprimed class and hence with its primed copy. It meets both arcs. If the first has ends $x,y$,
the other has ends $\bar x,\bar y$. Splitting each at a contact gives
\[
 2m(\{\gamma\})\le
 \sum_{z\in\{x,y,\bar x,\bar y\}}d_M(z,\gamma)\le 2l.
\]
Consequently $\Lambda_1\le l<\pi$.
\end{proof}

\section{Positive loss for systems of cuts}\label{sec:obstruction}

We prove Theorem~\ref{thm:examples}\,(2). We arrange short disjoint arcs around the boundary so that
their intersection numbers detect all the cuts. For a single cut, two arcs already force a shortcut.
With several cuts an arc may break into many pieces, and portions of other arcs may replace its
missing segments. We first show that a small defect forces the original pairing of the endpoints.
A count of independent cycles then leaves only an equality case, which we rule out using signed
intersection numbers.

\paragraph{A cycle of arcs.}
Fix $m=g+1$, $N=2m$, $b=\pi/m$ and $0<\kappa<b$. Choose $\eps>0$ so that
\begin{equation}\label{eq:margin}
 \kappa+(5m+12)\eps<b .
\end{equation}
Take the arc indices $i$ modulo $N$. On $C$ mark the grid points $p_i=ib$ and the endpoints
\[
 x_i=p_i-\eps,\qquad y_i=p_{i+1}+\eps\qquad(0\le i<N).
\]
Let $I_i$ be the short interval from $p_i$ to $p_{i+1}$. Begin with an annulus with outer
circle $C$. For each $i$ attach a rectangular band to the inner circle over $x_i,y_i$, along
disjoint small intervals, preserving orientability. Extend each band core radially to its endpoints
on $C$. This gives disjoint proper arcs $\beta_i$ directed from $x_i$ to $y_i$. Cap all boundary
components except $C$ by disks. Round the construction smoothly, leaving the ends radial. Denote
this surface by $M$.

The classes of the arcs generate $H_1(M,C;\Z)$. Indeed, before capping, the band cores closed along
the
annulus, together with $C$, generate absolute homology by retraction to a graph. Capping induces a
surjection on first homology. Now $[C]=0$, and the map $H_1(M;\Z)\to H_1(M,C;\Z)$ is an
isomorphism by the exact sequence of the pair.

To compute intersections, also cap $C$ and close the arcs by directed chords in the last disk.
This cap preserves first homology and its pairing. The endpoints alternate precisely for neighboring
indices. The cyclic order $x_i,x_{i+1},y_i,y_{i+1}$ gives the same intersection sign for every
ordered pair $i,i+1$. Thus the intersection matrix $Q$ acts, for one fixed sign $\sigma=\pm1$, by
\begin{equation}\label{eq:cycle}
 (Qz)_i=\sigma(z_{i+1}-z_{i-1}),\qquad z\in\Z^N .
\end{equation}
Its kernel consists of vectors constant on each parity class. Since the arc classes generate and
the pairing is nondegenerate, the genus is $(N-2)/2=g$. The indicator of each parity class $J$
belongs to this kernel, giving the integral relation $\sum_{i\in J}[\beta_i]=0$.

\paragraph{A smooth metric.}
Write $P$ for the unit round hemisphere with metric $g_P$ and boundary $C$. Construct a smooth map
$F$ from the surface to $P$ which projects an outer annulus radially onto $C$ and takes each
$\beta_i$ monotonically along the equatorial arc from $x_i$ to $y_i$ of length $b+2\eps$. To do
this, choose disjoint thin rectangles about the arcs. On a rectangle with longitudinal coordinate
$s\in[0,1]$ and transverse coordinate $u$, use equatorial angle
\[
 (1-\psi(s))(x_i+u)+\psi(s)(y_i-u),
\]
taking real lifts with $y_i-x_i=b+2\eps$. Here $\psi$ increases smoothly from zero to one and is
constant near both ends. The opposite signs of $u$ match the angular coordinates on the two radial
ends by orientability. These maps agree with angular projection on a sufficiently thin outer
annulus. In stereographic closed-disk coordinates multiply by a smooth cutoff supported in their
union with the annulus and equal to one near $C$ and all the cores. Extend by zero elsewhere.

Choose a smooth symmetric tensor $H$ positive definite in the interior and equal to
$dt^2+t^2d\theta^2$ near $C$, with $t$ the inward annulus coordinate and $\theta$ the boundary
angle. The metric
\begin{equation}\label{eq:map}
 G=F^*g_P+\lambda^2 H,\qquad \lambda>0,
\end{equation}
is positive definite even at $t=0$, where the pullback gives $d\theta^2$. The map $F$ does not
increase lengths and fixes $C$. Hence~\eqref{eq:fill} holds. Moreover $A\ge2\pi$ directly. Indeed
the area form of $P$ has a primitive since $P$ is a disk. Stokes' theorem and the boundary
identification give absolute integral $2\pi$ for its pullback, whose pointwise absolute value is
bounded by the area form of $G$. Choose $\lambda$ so small that
\[
 \length_G(\beta_i)\le b+2\eps+\lambda\length_H(\beta_i)<b+3\eps
 \qquad(0\le i<N).
\]

\paragraph{Intersection vectors.}
Fix $1\le j\le g-1=m-2$ and $\Gamma=\{\gamma_1,\ldots,\gamma_j\}\in\cuts_j$.
Perturb the arcs relative to their endpoints to meet all cuts transversely, keeping them disjoint
and preserving the strict length bounds. Denote the two collapsed points of cut $k$ by $z_k^-$
and $z_k^+$. Count crossings from the minus to the plus side positively and write
\[
 w_i=(\beta_i\cdot\gamma_k)_{k=1}^j\in\Z^j,\qquad v_i=w_i\bmod 2\in\F^j .
\]
We have
\begin{equation}\label{eq:integral}
 \sum_{i\in J}w_i=0\quad\text{for each parity class }J,\qquad
 \sum_{i=0}^{N-1}\Z w_i=\Z^j .
\end{equation}
The first assertion follows from the parity relations obtained from~\eqref{eq:cycle}. For the
second, the signed
intersection map on $H_1(M,C;\Z)$ hits each standard basis vector. Join corresponding points of
the two copies of $\gamma_k$ through the interior of the connected cut surface. After gluing,
the resulting loop crosses just that cut once and can be oriented to give the desired sign.
Now use integral generation by the arcs.

\paragraph{One cut.}
For $j=1$ write $\Gamma=\{\gamma\}$. By~\eqref{eq:integral} modulo two, some $v_i$ is nonzero.
Since the sum on its parity class vanishes, two distinct arcs of that class meet $\gamma$ oddly.
The following observation lets us use their four endpoints.

\begin{lemma}\label{lem:odd}
Let a proper arc $\beta$ from $x$ to $y$ cross a nonseparating interior circle $\gamma$ transversely
an odd number of times. In the separate quotient for $\gamma$, its endpoints can be joined to
distinct collapsed points with combined length at most $\length(\beta)$.
\end{lemma}
\begin{proof}
Use the prefix to the first crossing and the suffix from the last crossing. If they reach different
sides we are done. If they reach the same side, some intervening segment has ends on different
sides. Otherwise, labelling each segment end by the side it touches, the label would change only at
crossings. An odd number of changes would leave opposite labels. Append such a segment to the prefix
in the appropriate direction, using a free jump at its start. The three portions have disjoint
interiors in the parameter interval.
\end{proof}

Let $k$ be the smaller cyclic separation of these indices, so $2\le k\le N/2$. Lemma~\ref{lem:odd}
matches their four endpoints in pairs across the two arcs via the two collapsed points. The two
paths cost at most $2b+6\eps$ together. At $\eps=0$ the two possible matchings have total boundary
distances $2kb$ and
\[
 (k-1)b+\min(k+1,N-k-1)b.
\]
Both are at least $4b$, including $k=N/2$ since $N\ge6$. Moving each endpoint by $\eps$ lowers
either total by at most $4\eps$. Applying~\eqref{eq:all} to the two matched pairs yields
\[
 4b-4\eps\le 2b+6\eps+2\delta(\{\gamma\}),
 \qquad \delta(\{\gamma\})\ge b-5\eps>\kappa .
\]
In particular $\delta_1(M)\ge\kappa$. In genus two, taking $\kappa=7\pi/24$ gives
$\delta_*(M)\ge7\pi/24$.

\paragraph{Several cuts.}
Return to $1\le j\le g-1$. Suppose for a contradiction that $d=\delta(\Gamma)<\kappa/m$. Put
\begin{equation}\label{eq:slack}
 a=b+3\eps,\qquad u=d+5\eps,\qquad mu+12\eps<b,
\end{equation}
where the inequality follows from~\eqref{eq:margin}. By~\eqref{eq:all}, every chain in the
separate quotient between boundary points costs at least their circle distance minus $d$.

For $S$ contained in one parity class, let $H_S$ be the graph of the arcs $\beta_i$, $i\in S$,
cut into segments by $\Gamma$. Its edges are these segments with their actual lengths. Its
vertices are the terminals $x_i,y_i$ and the collapsed points met by the segments. We retain
loops and multiple edges. A graph walk gives an admissible chain. Each crossing contributes one
edge end at each side of its cut, so every nonterminal has even degree if
$\sum_{i\in S}v_i=0$. Call such a set $S$ a zero-sum set.

\begin{lemma}\label{lem:pairing}
For either parity class $J$, each pair $x_i,y_i$ with $i\in J$ lies in a single component $K_i$ of
$H_J$. No $K_i$ contains any other terminal.
\end{lemma}
\begin{proof}
Assign $x_i,y_i$ the grid points $p_i,p_{i+1}$, respectively. Within a parity class these
assignments are all distinct. Let $S\subseteq J$ be a nonempty zero-sum set. Two terminals
in the same component of $H_S$ can be paired first in a decomposition into edge-disjoint
terminal paths and closed trails. Indeed, remove a simple path joining them. Only the remaining
terminals have odd degree. Each component contains an even number of them, so we may repeat until
none remain. Any remaining edges split into closed trails.

Each of the $|S|$ paths costs at least $b-2\eps-d=a-u$. A path joining terminals assigned to
nonadjacent grid points
costs at least $a-u+b$. This would make the total length at least $|S|(a-u)+b>|S|a$,
an impossibility. Hence the grid points of any two terminals in a component are adjacent.
The grid cycle has no triangles and each component has an even number of terminals. Thus any
component containing terminals has just two terminals.

For $S$ proper in $J$, the occupied grid points induce a union of paths in the grid cycle.
Their perfect matching is unique, by successively matching the end vertices. Pairing the ends
of the original arcs gives such a matching. For $S=J$ the whole cycle would also admit the
shifted matching. To exclude it, observe that the $m$ vectors $v_i$, $i\in J$, have a space
of relations of dimension at least $m-j\ge2$ over $\F$. Besides the all-ones relation
from~\eqref{eq:integral}, there is a nonzero relation of proper support. Its support and
complement are nonempty proper zero-sum sets. Their paths remain in $H_J$, pairing $x_i$
with $y_i$ for every $i\in J$.
\end{proof}

\paragraph{Restoring the crossings.}
For each $J$, contract every component of $H_J$ to a vertex, including components with no
terminals. For each cut met by this class add one edge between the vertices containing its two
sides. Denote the resulting multigraph by $R_J$. For the moment suppress $J$ from the counts.
Write $v,e,c$ for the numbers of vertices, edges and connected components of $R_J$, and put
$r=\dim_{\F}\operatorname{span}\{v_i:i\in J\}$.

\begin{lemma}\label{lem:cycles}
Under the assumption $d<\kappa/m$, both parity classes satisfy
\[
 v=m,\qquad e=j,\qquad r=m-c=j/2 .
\]
Moreover, if $T\subseteq J$ is nonempty and $W_i$ is the total length of the edges of $K_i$, then
\begin{equation}\label{eq:budget}
 \sum_{i\in T} W_i < |T|a+r u .
\end{equation}
\end{lemma}
\begin{proof}
Follow each original arc, traversing the corresponding added edge at each crossing. Its endpoints
belong to the same $K_i$ by Lemma~\ref{lem:pairing}, so it gives a closed walk in $R_J$. Its
edge multiplicities modulo two give $v_i$ after omission of unused coordinates. Consequently
\[
 r\le e-v+c .
\]
Indeed, a spanning forest has $v-c$ edges and any cycle modulo two is determined by its
coordinates off the forest, since any forest with an edge has a vertex of degree one.

Every component of $R_J$ contains some such walk, possibly constant, since every vertex comes
from segments of original arcs. Walks in distinct components use disjoint edge sets. Thus
$\sum_{i\in J}v_i=0$ gives a separate relation on each component, with disjoint nonempty
supports. Hence $r\le m-c$. Adding the two estimates gives
\[
 2r\le e-v+m\le j ,
\]
as $e\le j$ and $v\ge m$. The two ranks sum to at least $j$ by~\eqref{eq:integral} modulo two.
Thus both ranks equal $j/2$, and all inequalities above are equalities. This already rules out odd
$j$. For even $j$ we have $e=j$ and $v=m$, so every cut meets both classes and every vertex of $R_J$
comes from a $K_i$.

In a component of $R_J$ with $t$ vertices, the corresponding $K_i$ together contain exactly the
segments of the $t$ arcs starting there. Their total length is less than $ta$. Each $K_i$ costs
at least $a-u$ by its terminal pair. If $s\ge1$ of the $t$ vertices are selected, the selected
length is therefore less than $sa+(t-s)u$. Summing over components meeting $T$ gives
\eqref{eq:budget}, since the sum of $t-1$ over all components is $m-c=r$.
\end{proof}

\paragraph{Labels on the two sides of a cut.}
It remains to exclude the equality case of Lemma~\ref{lem:cycles}. A collapsed point $z$ belongs
to a component $K_i$ of one parity and a component $K_h$ of the other. Each component admits a
trail from one terminal to the other using all its edges. Indeed, join the two odd vertices by
an extra edge, follow unused edges to make a circuit and splice in further circuits until all
edges are used, then remove the extra edge. Thus $z$ can reach a terminal in each component at
combined cost at most $(W_i+W_h)/2<a+ru$, using~\eqref{eq:budget} for the two singletons.
If $I_i$ and $I_h$ were not adjacent, the cyclic separation of $i,h$ would be odd and at least
three. Any two terminals, one from each component, would then cost at least
$2b-2\eps-d=a-u+b>a+ru$, by~\eqref{eq:slack} and $r+1\le m$. So the intervals share a
unique grid point. Label $z$ by its index in $\Z/N\Z$. Label $x_i$ by $i$ and $y_i$ by $i+1$.
Every vertex in $K_i$ now has label $i$ or $i+1$.

\begin{lemma}\label{lem:change}
There is exactly one segment with different endpoint labels in each $K_i$ and exactly one in each
original arc. In $K_i$ that segment is directed from label $i$ to label $i+1$.
\end{lemma}
\begin{proof}
Consider a segment of length $\ell$ in $K_i$ with different labels. Traverse it from label $i$
to label $i+1$, independently of its orientation. Extend this path on the left from $x_{i-1}$
and on the right to $y_{i+1}$. If the left end is $x_i$, the extension costs $b$ along $C$.
Otherwise the left end is a collapsed point belonging also to $K_{i-1}$, so the extension
costs at most $W_{i-1}$. On the right we likewise pay $b$ or at most $W_{i+1}$.

The two neighboring components are distinct and belong to the same parity class.
Apply~\eqref{eq:budget} to whichever of them are used and bound each boundary extension by $b<a$.
The extensions together cost at most $2a+ru$, also when both run along $C$. The outer endpoints have
circle distance at least $3b-2\eps$, since $N\ge6$.
It follows that
\begin{equation}\label{eq:segment}
 \ell\ge 3b-2\eps-d-2a-ru
       = a-(r+1)u-6\eps > a/2 .
\end{equation}
The last inequality uses $2(r+1)=j+2\le m$ and~\eqref{eq:slack}.

Each original arc has length less than $a$ and therefore contains at most one such segment.
Each $K_i$ needs at least one to connect its terminals. There are $m$ arcs and $m$ components
per class, so both counts are exact. The segment in $K_i$ need not come from $\beta_i$.

Use the original orientations. At each collapsed point the incoming and outgoing counts in
each parity class agree by the signed sum in~\eqref{eq:integral}. In $K_i$ the only source is
$x_i$ and the only sink is $y_i$, each of unit strength. Summing outdegree minus indegree over the
vertices of $K_i$ labeled $i$ gives one. The unique segment between the two labels must therefore
point from $i$ to $i+1$.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:examples}\,(2)]
Write $q(z)$ for the label of a collapsed point and set
$h_k=q(z_k^+)-q(z_k^-)\in\Z/N\Z$. Follow $\beta_i$ from $x_i$ to $y_i$, including the changes
of side at crossings. Its total label increment is one. By Lemma~\ref{lem:change} the ordinary
segments already contribute one, even if the unique segment with different labels lies outside
$K_i$.
Thus the crossings contribute
\[
 \sum_{k=1}^j (w_i)_k h_k=0\quad\text{in }\Z/N\Z\qquad(0\le i<N).
\]
Since the $w_i$ generate $\Z^j$ by~\eqref{eq:integral}, all $h_k$ vanish. Each grid point belongs
to just one interval of each parity. Hence the two sides of every cut lie in the same component
for each parity, making all edges of $R_J$ loops. This gives $c=m$, contradicting
$m-c=j/2>0$.

We have proved $\delta(\Gamma)\ge\kappa/m$ for every such system. Taking the infimum for each
$j$ and using the stronger single-cut estimate completes the proof.
\end{proof}

\section{Combining cuts in several pieces}\label{sec:tree}

We return to the notation of Theorem~\ref{thm:tree}. On a tree edge the two pieces have different
uses for the same weighted circle. The parent pays for a hemisphere there. The child uses that
circle as its external boundary. The two areas cancel exactly, leaving only the cost of repairing
the defects.

\begin{proof}[Proof of Theorem~\ref{thm:tree}]
Fix the decomposition and all weights. On a tree boundary of $P_v$ insert a thin band $0\le
t\le\rho$ with metric
\[
 dt^2+f(t,s)^2ds^2,\qquad f(0,s)=1,\quad f(\rho,s)=w(s),
 \quad w(s)\le f(t,s)\le1 ,
\]
where $s$ denotes original arclength. Use smooth interpolation. Projection onto the weighted circle
cannot increase length, and the cost in area tends to zero. On the boundary corresponding to each
child $z$ close the far end by a round hemisphere of circumference $L_z$. Leave the far end at the
incoming circle open. For the root leave $C$ unchanged. Cap all copies outside the tree with
separate disks of arbitrarily small area as in Section~\ref{sec:repair}.

The resulting surface $Y_v$ has the genus of $P_v$ and one boundary of circumference $L_v$. Its
boundary distances dominate $D_v$. Indeed any excursion into a hemisphere can be replaced by an
equatorial arc of no greater length, and travel in the bands projects to weighted travel, including
repeated visits to the incoming band. Travel in each small disk gives a free jump only on its own
circle. The same comparison holds after smoothing from above.

Use Lemma~\ref{lem:band} on $Y_v$ and the disk or genus-one estimate at circumference $L_v$. Letting
the band, small disk and smoothing costs tend to zero gives
\begin{equation}\label{eq:piece}
 \frac{L_v^2}{2\pi}\le
 \area(P_v)+\sum_{z\text{ child of }v}\frac{L_z^2}{2\pi}+L_v e_v .
\end{equation}
Summing over all vertices cancels one term for each nonroot vertex. The pieces have disjoint
interiors and $L_o=2\pi$, proving~\eqref{eq:tree}.
\end{proof}

\paragraph{An exact case.}
Suppose all cuts separate and each incoming circle is isometric for its original arclength in the
surface made from the piece and its descendants. Use unit weights. The graph is a tree, and paths in
the piece are also paths in that larger surface. Every $e_v$ vanishes. Consequently $A\ge 2\pi$
by~\eqref{eq:tree}. Theorem~\ref{thm:tree} also allows positive defects on individual pieces if
their weighted sum can be made arbitrarily small along a sequence of decompositions.

\paragraph{Comparison with short paths.}
Put $\mathcal H=H_1(M,C;\F)$. The exact sequence of the pair identifies $\mathcal H$ with
$H_1(M;\F)$ since $C$ is connected and null homologous. Closing a path along $C$ gives this
identification. Write $\omega$ for the mod-two intersection form. For a $1$-Lipschitz map
$\alpha:C\to[0,\pi]$ with $\alpha(x)+\alpha(\bar x)=\pi$, define
\[
 V(\alpha)=\operatorname{span}_{\F}\{[\beta]:\ \beta\text{ joins }x,y\in C,\
                  \length(\beta)<\alpha(x)+\alpha(y)\}.
\]
Use all rectifiable paths, allowing coincident endpoints and arbitrary boundary contacts. A low
intersection rank suffices for the joint test.

\begin{proposition}\label{prop:profile}
If $\rk(\omega|_{V(\alpha)})\le2$ for some such $\alpha$, then $\Lambda_{g-1}\ge\pi$.
\end{proposition}
\begin{proof}
Let $f(p)=\max_{x\in C}(\alpha(x)-d_M(x,p))$. This function is $1$-Lipschitz and equals $\alpha$ on
$C$. Fix a small $\eps>0$ and write $N_\eps=\{p:d_M(p,C)<\eps\}$, taking $\eps$ small enough for
normal coordinates. The compact set
\[
 C\cup\{f\ge 4\eps\}
\]
is connected, since a shortest path to a maximizing boundary point stays in the superlevel set.
Enclose it in a smooth compact connected subsurface $U$ inside $N_\eps\cup\{f>3\eps\}$ by taking a
smooth cutoff and a regular level.

Every loop in $U$ represents a class in $V(\alpha)$. Indeed subdivide a piecewise smooth
representative into segments shorter than $\eps$, each in one of the two open sets. At each vertex
in $N_\eps$ use the normal connector to $C$, and elsewhere a shortest path to a maximizing boundary
point. On a segment in $\{f>3\eps\}$ either connector has length less than $\alpha(x)-\eps$, where
$x$ denotes its boundary end. For a normal connector this follows from $\alpha(x)>2\eps$. Thus
adjoining the two connectors gives a qualifying path. A segment in $N_\eps$ contributes zero by
retraction. All added connectors cancel in pairs. Handle loops in $U$ preserve their intersection
numbers in $M$, so $U$ has genus at most one.

Now choose $g-1$ successive nonseparating circles outside $U$. At each step the current connected
surface $X$ has genus greater than one before the cut. If the complementary pieces of $U$ in $X$
have genera $h_i$ and meet $U$ along $b_i$ circles each, Euler characteristic gives
\[
 \gen(X)-\gen(U)=\sum_i(h_i+b_i-1)>0 .
\]
A positive $h_i$ supplies a nonseparating circle. If $b_i\ge2$, a parallel copy of one attaching
circle in the piece also works, since another attachment keeps the complement connected. These cuts
give $\Gamma\in\cuts_{g-1}$. On $\Gamma$ one has $f<4\eps$, so $d_M(x,\Gamma)\ge\alpha(x)-4\eps$.
Hence $m(\Gamma)\ge\pi-8\eps$. Let $\eps$ tend to zero.
\end{proof}

For $r>0$ let $N_r=\{p\in M:d_M(p,C)<r\}$. Its genus is the supremum of the genera of its compact
connected subsurfaces. For $\alpha\equiv\pi/2$ every qualifying path lies in $N_{\pi/2}$ by
measuring from its nearer end. If this neighborhood has genus at most one, the rank condition
follows. Indeed a finite spanning family of such paths and $C$ lie in a compact connected subsurface
of that neighborhood, whose intersection form has rank at most two. Thus $\gen(N_{\pi/2})\le1$
implies $A\ge2\pi$ by Proposition~\ref{prop:profile}, \eqref{eq:comparison} and
Theorem~\ref{thm:cut}. Theorem~\ref{thm:examples}\,(1) shows that the separate test can succeed even
when the rank exceeds two for every $\alpha$.

\paragraph{The least possible genus of failure.}
If there exists any counterexample, let $g_*$ be the least genus admitting one. No minimizing metric
is assumed to exist. For every counterexample of genus $g_*$ the proof of Theorem~\ref{thm:cut}
works with any $1\le j\le g_*$, since the repaired surface then has genus strictly below $g_*$.
Consequently
\begin{equation}\label{eq:first}
 \delta_j(M)\ge \frac{2\pi-A}{2\pi}>0\qquad(1\le j\le g_*).
\end{equation}
Theorem~\ref{thm:examples}\,(2) shows that simultaneous positivity for $1\le j\le g-1$ is compatible
with $A\ge2\pi$ in every genus $g\ge2$. The case $j=g$ in~\eqref{eq:first} is a further requirement.
Our construction gives no estimate for it, since the relation space in Lemma~\ref{lem:pairing} could
then have dimension one.

\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify
calculations, prepare the figure, and draft and revise the manuscript. The author takes full
responsibility for the content of this paper.

\begingroup
\linespread{1.00}
\endgroup
\end{document}